\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs,graphicx,array}
\usepackage[hmargin=1in,vmargin=0.90in]{geometry}
\usepackage{xcolor,tikz}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue,pdfstartview=FitH]{hyperref}
\pdftrailerid{}
\input glyphtounicode
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\title[A Systematic Failure in Ptolemy's Predictions of Planetary Motion]{A Systematic Failure in Ptolemy's\\Predictions of Planetary Motion}
\author{C. M. Hong}
\address{Orchestration AI, Inc.}
\date{30 December 2026.\qquad DOI: \href{https://doi.org/10.5281/zenodo.25777511}{10.5281/zenodo.25777511}}
\keywords{Ptolemy, Almagest, planetary stations, retrograde motion, Mars, Mercury, equant, history of astronomy, Lean 4}
\hypersetup{pdfproducer={},pdfcreator={},pdftitle={},pdfauthor={},pdfsubject={},pdfkeywords={}}
\begin{document}
\begin{abstract}
For centuries astronomers used Ptolemy's tables to predict when the planets reverse their apparent motion. His table of stations assigns one pair of turning points to two mirror-image positions of the epicycle. In both, the epicycle's centre is equally distant from the observer, but it approaches in one and recedes in the other. Hadravová and Hadrava showed that this radial motion breaks the symmetry the table assumes. We test all 145 paired entries for the five planets against Ptolemy's own planar models. In 131 pairs, at the very angle listed for the first station, the model has the planet moving forward in one position and backward in the other. In all 145 the two first stations differ by more than one arcminute of anomaly, so no shared entry can be exact for both. For Mars, averaged over 60 equally spaced positions, the table gives the model's direction over 99.3\% of the anomaly circle. Yet the model moves forward over 4.18\% of the arc the table calls retrograde. We derive the rule that replaces the assumed symmetry: the second station in one position mirrors the first station in the other. Interval arithmetic certifies the tests of the printed entries. Lean~4 verifies the one-arcminute bound and an exact counterexample for Mars.
\end{abstract}
\maketitle

\section{One row, two directions}

A station is an instant at which the planet's apparent longitude ceases to increase or decrease before reversing direction. In Book XII of the \emph{Almagest} (mid-second century AD), Ptolemy gives a practical way to locate these reversals. Each interior row pairs two mean centres on opposite sides of the line of apsides. Each planet has two entries in that row. These are boundaries in the angle around the epicycle, measured from its apparent apogee, the outward continuation of the line from the observer to its centre.

Ptolemy assigns the first two columns to mean longitude in steps of $6^\circ$. In XII.7 he prescribes obtaining the second station by taking \textquotedblleft the difference from $360^\circ$ of the amount for first station\textquotedblright\ on the same line \cite[XII.7, p.~587]{toomer}. George of Trebizond's Latin likewise specifies each row \cite{pal}. There are $31$ rows. The two apsidal rows have a single argument modulo $360^\circ$. Each of the remaining $29$ rows contains five planet-specific comparisons.

At the listed first station itself, the two directions disagree in 131 cases (Table~\ref{results}). This count depends on the entries. The next theorem asks what would happen if we could replace each entry by any angle we pleased.

\begin{theorem}\label{universal}
For each of Saturn, Jupiter, Mars, Venus and Mercury, let $M=6^\circ,12^\circ,\ldots,174^\circ$ and compare the configurations at $M$ and $360^\circ-M$ in the fixed-apsides planar model of Section~\ref{five}. Their first stationary anomalies differ by more than $1'$. At every anomaly strictly between them one configuration is direct and the other retrograde.
\end{theorem}

The interval measures angle on the epicycle, not travelled longitude on the sky. At any point inside it, a common direction prediction must fail for at least one argument. The issue is visible even in a perfect copy of the table. Hadravov\'a and Hadrava \cite[ch.~24]{hh} identified the dynamical cause and quantified the effect. Our question is whether any paired entry escapes it, including those nearest an apsis. Section~\ref{five} proves the bound and Appendix~\ref{mercury} examines two of their printed formulas.

We begin with Mars. The Mars entries below are from Toomer's translation \cite[XII.8, p.~588]{toomer}.

\begin{center}
\begin{tabular}{ccc}
\toprule
Mean centre $M$ & First station of Mars & Second station of Mars\\
\midrule
$90^\circ$ or $270^\circ$ & $162^\circ18'$ & $197^\circ42'$\\
\bottomrule
\end{tabular}
\end{center}

Call the open interval between these entries the \emph{tabular retrograde interval}. This uses the convention of XII.1 \cite[XII.1]{toomer} that the arc toward epicycle perigee between stations is retrograde. We compare the signs of instantaneous motion in the planar model at admissible states, allowing the initial epicycle phase to vary. The two entries are thresholds at fixed $M$. They are not a claim that $M$ remains fixed during an actual retrogradation.

\begin{theorem}\label{main}
Put $A=\pi-\arcsin(7/25)$. At $M=90^\circ$ the model gives direct motion for every apparent anomaly $a$ with
\[
 162^\circ18'\leq a\leq A,\qquad A>163^\circ18'.
\]
At $a=A$ the motion is direct for $M=90^\circ$ and retrograde for $M=270^\circ$. Both cases have the same observer-to-centre distance.
\end{theorem}

Why does this row fail? The two Mars entries agree in Toomer and the Latin witness \cite{toomer,pal}. Their sum is exactly $360^\circ$, as XII.7 requires. Even replacing both entries by numbers of unlimited precision would leave one pair of boundaries for two configurations that require different answers. The difficulty lies in the symmetry assumed by the rule.

\section{The symmetry of a moving epicycle}

Write $C$ for the centre of an epicycle of radius $r>0$, $P$ for the planet and $O$ for the observer. In fixed axes let $C$ have polar coordinates $(R,\lambda)$ and let the vector $P-C$ have direction $\psi$. Set $a=\psi-\lambda$. At the instant of interest, resolve both position and inertial velocity along the outward radial direction and its positive perpendicular. With $h=\dot R$, $\ell=\dot\lambda$ and $w=\dot\psi$, these components are
\[
 P=(R+r\cos a,r\sin a),\qquad
 \dot P=(h-wr\sin a,R\ell+wr\cos a).
\]
For $P\ne O$ the angular velocity has the sign of $J=\det(P,\dot P)$. Indeed a local angle relative to $P(0)$ is
\[
 \arctan\frac{\det(P(0),P(t))}{P(0)\cdot P(t)}.
\]
Its derivative at zero is $J/|P(0)|^2$. Expansion gives
\begin{equation}\label{polar}
 J_h(a)=R^2\ell+r^2w+Rr(\ell+w)\cos a-rh\sin a.
\end{equation}

\begin{proposition}\label{sym}
With the centre and its velocity fixed, an off-axis stationary anomaly and its complement to a full turn can both be stationary only if $h=0$. For $h=0$ the station equation is invariant under complementation.
\end{proposition}
\begin{proof}
Subtracting gives $J_h(2\pi-a)-J_h(a)=2rh\sin a$. The off-axis hypothesis says $\sin a\ne0$.
\end{proof}

The identity that holds without the restriction is $J_{-h}(2\pi-a)=J_h(a)$. Thus reversing radial motion and reflecting the anomaly together preserve the station equation. Reflecting only the anomaly generally changes it. The concentric construction in XII.1 has constant $R$, so it passes this test. In the eccentric model, even the best possible first-station entry cannot make its complement an exact second station at that same state of the centre when Proposition~\ref{sym} applies.

\section{An exact Mars calculation}

We take the deferent radius as $60$, its centre as $(6,0)$, the equant as $(12,0)$ and $O=(0,0)$. The epicycle radius is $r=39;30=79/2$. These are the parameters and orientation of \emph{Almagest} X.9, where the planet's epicycle radius points in the direction of the mean Sun \cite[X.9, XII.4]{toomer}. The axes initially treat the apsides as fixed. In IX.3 \cite[pp.~425--426]{toomer} the daily mean motions in longitude and anomaly, respectively, in sexagesimal degrees are
\[
 n=0;31,26,36,53,51,33,\qquad m=0;27,41,40,19,20,58.
\]
Normalize time so that the equant ray advances one radian per unit time. The epicycle radius then turns in fixed axes at $w=1+m/n$. Direct rational comparison gives $1.880\leq w\leq1.882$. We retain this whole range in the sign test.

\subsection*{The moving centre}
Let $s=1$ at $90^\circ$ and $s=-1$ at $270^\circ$. With local time $t$ from that configuration, the equant ray points along $(-s\sin t,s\cos t)$. Its positive intersection with the deferent is
\begin{align*}
 d_s(t)&=6s\sin t+\sqrt{3564+36\sin^2t},\\
 C_s(t)&=(12-sd_s(t)\sin t,\;sd_s(t)\cos t).
\end{align*}
Substitution gives $|C_s(t)-(6,0)|^2=3600$. The square root exceeds $|6s\sin t|$. Put $D=\sqrt{3564}$ and $R=\sqrt{3708}$. Differentiation gives
\[
 C_s(0)=(12,sD),\qquad \dot C_s(0)=(-sD,6).
\]
Consequently $|C_s(0)|=R$, $C_s(0)\cdot\dot C_s(0)=-6sD$ and $\det(C_s(0),\dot C_s(0))=3636$. Figure~\ref{geometry} shows why equal distances can have opposite rates of change.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.014in,y=0.014in,>=stealth,font=\small]
\foreach \s/\xx/\ang/\ink in {1/0/90/inkblue,-1/193/270/teal!75!black}{
\begin{scope}[shift={(\xx,0)}]
\coordinate (C) at (12,{\s*sqrt(3564)});
\draw[gray!80] (6,0) circle[radius=60];
\draw[dashed,gray] (12,0)--(C);
\draw[gray!65] (-40,0)--(48,0);
\draw[\ink,thick] (C) circle[radius=39.5];
\draw[black!75] (0,0)--(C);
\draw[\ink,very thick,->] (C)--({12*(1-\s*0.46)},{\s*sqrt(3564)*(1-\s*0.46)});
\fill[\ink] (C) circle[radius=2.1];
\node[anchor=east] at (9,{\s*sqrt(3564)+10*\s}) {$C$};
\node[anchor=west,text=\ink,fill=white,inner sep=1pt] at (57,{\s*sqrt(3564)-14}) {$\dot R\ifnum\s=1 <\else >\fi 0$};
\foreach \u/\v/\lab in {0/-12/O,6/6/F,12/24/E}{
\fill (\u,0) circle[radius=1.45];
\draw[thin] (\u,0)--(\v,{-12*\s});
\node[fill=white,inner sep=0.8pt] at (\v,{-18*\s}) {$\lab$};}
\node at (6,{-76*\s}) {$M=\ang^\circ$};
\end{scope}}
\end{tikzpicture}
\caption{The two configurations of the Mars row. The grey deferent has centre $F=(6,0)$, with observer $O=(0,0)$ and equant $E=(12,0)$. Each coloured circle is an epicycle. The arrows show only the radial component of the velocity of $C$, enlarged equally for visibility. The centre approaches $O$ on the left and recedes on the right.}
\label{geometry}
\end{figure}

\subsection*{The moving planet}
Let $\mathcal R_b$ denote rotation by $b$ in the positive sense. An initial apparent anomaly $a$ gives
\[
 P_s(t)=C_s(t)+\mathcal R_{wt}\left(\frac rR\mathcal R_a C_s(0)\right).
\]
The rotating vector has length $r$. In particular $R>r$ excludes a planet at the observer at the test instant. Writing $J_s$ for the determinant at that instant, we obtain from \eqref{polar}
\begin{equation}\label{test}
 R J_s(a)=R(3636+r^2w)+r\big[(3636+3708w)\cos a+6sD\sin a\big].
\end{equation}
The subscript here labels the two configurations, whereas in \eqref{polar} it labels radial speed.

\begin{proof}[Proof of Theorem~\ref{main}]
We have $\cos A=-24/25$ and $\sin A=7/25$. To locate $A$ without rounding, use $\pi>3.09$ and $\sin x>x-x^3/4$ for $0<x\leq1$. The latter bound at $x=0.286$ exceeds $7/25$. Thus $\arcsin(7/25)<0.286<167\pi/1800$, giving the stated margin. For the first bound, $\cos(\pi/6)=\sqrt3/2$ and $\sqrt3<1.733$ give $\sin(\pi/12)>0.2575$ by the double-angle identity. Now $\pi/12>\sin(\pi/12)$.

Squaring positive bounds gives $59.69<D<59.70$ and $60.89<R<60.90$. For the positive configuration, \eqref{test} at $A$ is bounded below by
\[
 60.89(3636+r^2\,1.880)
 -\frac{24r}{25}(3636+3708\cdot1.882)
 +\frac{42r}{25}\,59.69>0.
\]
For the negative configuration it is bounded above by
\[
 60.90(3636+r^2\,1.882)
 -\frac{24r}{25}(3636+3708\cdot1.880)
 -\frac{42r}{25}\,59.69<0.
\]
All terminating decimals here are exact rationals. Throughout $[162^\circ18',A]$ both sine and cosine are at least their values at $A$. Their coefficients in \eqref{test} for $s=1$ are positive. Hence the lower bound holds throughout this interval. Its interior lies between the printed stations, as does $A$ itself.
\end{proof}

\section{Two checks on the interpretation}

\subsection*{Which angle indexes the row?}
The mean centre is measured at the equant and the true centre at the observer. We follow the worked example in XII.7 and Chab\'as and Goldstein \cite[pp.~117--118, fig.~17]{cg}. They describe the stations as \textquotedblleft symmetrical with respect to $OC$\textquotedblright. Van Dalen \cite[p.~446]{vd} instead describes the \emph{Almagest} argument as the true centre and explains the full-turn sum with \textquotedblleft Since the problem is symmetrical\textquotedblright. The tabular construction indeed has that symmetry. Equation~\eqref{polar} tests whether the moving model does.

Even the alternative interpretation gives a sign error. At a true centre of $90^\circ$ the epicycle centre is $(0,D)$. Write its velocity as $(u,v)$. Tangency to the deferent and unit angular speed around the equant give
\[
 -6u+Dv=0,\qquad -12v-Du=3708.
\]
Thus $(u,v)=(-kD,-6k)$ with $k=3708/3636$. In \eqref{polar} the distance is now $D$, the radial speed $-6k$ and the angular speed $k$. At $A$ this gives
\[
 3564k+r^2w-\frac{24}{25}Dr(k+w)+\frac{42}{25}rk>0,
\]
using $D<59.70$ and the same bounds on $w$.

\subsection*{What if the apsidal line advances?}
Let the axis advance at a fraction $z$ of the mean longitudinal rate, $0\leq z\leq 10^{-4}$. In its rotating frame the normalized rate becomes $w_z=1+(m/n)/(1-z)$. Since $0.880\leq m/n<0.881$, we still have $1.880\leq w_z\leq1.882$. To recover the inertial angular rate in the original units one multiplies the rotating-frame rate by $1-z$ and adds $z$. This preserves the positive sign at $A$ for the $90^\circ$ mean centre.

\section{The size of the effect for Mars}

The symmetry gives a corrected rule. Reflection in the apsidal line sends the equant ray at $M$ to the ray at $2\pi-M$ and preserves the deferent. Consequently $R(2\pi-M)=R(M)$. Differentiation reverses the radial speed, while the polar longitude changes sign under reflection and its derivative is even. With the same $w$, the identity following Proposition~\ref{sym} therefore pairs zeros on opposite halves of the epicycle. Whenever each half has a unique interior zero, the thresholds satisfy
\[
 a_2(M)=2\pi-a_1(2\pi-M).
\]
This relates two configurations. It does not predict the elapsed time between successive stations on a single orbit.

\begin{table}[ht]
\caption{Mars station anomalies in degrees at fixed mean centre. The last four rows are numerical calculations with the rates in Section~3.}
\centering\small
\begin{tabular}{@{}lrr@{}}
\toprule
Calculation & $M=90^\circ$ & $M=270^\circ$\\
\midrule
First station, \emph{Almagest} XII.8 & 162.3000 & 162.3000\\
First station, MacMinn (7)--(10) as printed & 162.6769 & 162.6769\\
First station, corrected (7)--(10), equivalently $h=0$ here & 162.6846 & 162.6846\\
First station, moving model & 164.5139 & 160.6467\\
Second station, moving model & 199.3533 & 195.4861\\
\bottomrule
\end{tabular}
\end{table}

Table~1 gives the thresholds. At $90^\circ$ the first threshold shifts by $2.214^\circ$ from the table. Of this, $0.385^\circ$ separates the table from the calculation with exact angular rates and $h=0$. Restoring radial motion accounts for the remaining $1.829^\circ$. At $A$, the part of $RJ_s$ independent of $s$ is about $-2229.17$. The radial contribution is about $+3961.64$ or $-3961.64$. It alone reverses the sign in the first configuration.

For a different comparison, start a moving orbit at $a=162^\circ18'$ in each column. Advance the equant by $nt$ and the epicycle radius by $(n+m)t$ in degrees for $t$ days. Numerical differentiation and bisection locate a station about $5.36$ days later in the first case and $3.21$ days earlier in the second. The corresponding absolute changes of apparent longitude are only $10.51'$ and $4.16'$. A shift of several days can therefore accompany a small displacement on the sky. These examples specify initial states without assigning historical dates.

\subsection*{How often does the direction agree?}
We used both Mars columns of Toomer's table \cite[XII.8, p.~588]{toomer} at the $60$ distinct arguments $M=0^\circ,6^\circ,\ldots,354^\circ$. At each $M$ we solved \eqref{polar} for the two boundaries $a_1,a_2$ and checked them separately by finite differences. For tabular boundaries $u,v$ the retrograde intervals overlap in every case, so the fraction of the full circle assigned the wrong sign is
\[
 \frac{|u-a_1|+|v-a_2|}{360^\circ}.
\]
Giving each argument equal weight, the mean disagreement is $0.70\%$ of the circle. Restricting to the tabular retrograde arc at each argument, the mean fraction actually direct is $4.18\%$. Over the $120$ thresholds the mean absolute error is $1.26^\circ$ and the largest is $2.27^\circ$. These are geometric comparisons with the moving model. They give neither a frequency over calendar time nor an accuracy estimate against observations.

\subsection*{Opposite directions in every paired row}
Let $u$ be the first station in a row. In every one of the $29$ interior rows, set $a=u+6'$ for \emph{both} arguments. For example, the $90^\circ/270^\circ$ row gives $a=162^\circ24'$. In all these rows the table places both configurations inside the retrograde interval, yet the model gives
\[
 J(M,a)>0,\qquad J(360^\circ-M,a)<0
 \qquad M=6^\circ,12^\circ,\ldots,174^\circ.
\]
Here $J(M,a)$ denotes \eqref{polar} evaluated at mean centre $M$. By reflection, $360^\circ-a$ gives the reverse mismatch near the other end of the same interval. 

The signs persist throughout $u+4'\le a\le u+8'$. Thus even if the shared first entry shifts by up to $2'$ in either direction, the six-minute test still works. At $138^\circ$ Toomer prints $167^\circ08'$ but notes that the variant $167^\circ10'$ may be preferable \cite[p.~588]{toomer}. The six-minute test works with either reading.

\subsection*{The two apsidal rows}
At $0^\circ$ and $180^\circ$ use $a=u-30''$ instead. In both cases the table still gives direct motion while the model gives retrograde motion. This test uses a finer scale than the one-minute tabulation. At the apsides the symmetry itself is exact.

\subsection*{Certificate for the row tests}
Here are details sufficient to reproduce the finite test in \texttt{check.py}. Write $c=\cos M$, $s=\sin M$, $d=\sqrt{3600-36s^2}$ and $f=d-6c$. From the equant ray,
\[
 C=(12+fc,fs),\qquad C'=f'(c,s)+f(-s,c),\qquad f'=6sf/d .
\]
Put $B=\det(C,C')$, $H=C\cdot C'$ and $R=|C|$. Substitute $R^2\ell=B$ and $Rh=H$ in \eqref{polar} to test the sign of
\[
 RJ=R(B+r^2w)+r\big[(B+wR^2)\cos a-H\sin a\big].
\]
The script encloses each operation between multiples of $10^{-18}$ rounded outwards. It bounds $\pi$ by Machin's identity using $16$ terms and the next term of each arctangent series, and uses integer square roots for the radicals. Reflection keeps all trigonometric arguments below $4$ radians in absolute value. Taylor polynomials of degrees $35$ for sine and $34$ for cosine have errors below $10^{-18}$ here, by the next nonzero terms. The resulting $60$ intervals for $RJ$ all exclude zero. The log gives integer bounds on $10^6 RJ$. To certify the full four-minute interval for each paired argument, the script repeats the sign test on $64$ adjacent closed intervals of width $1/16$ arcminute.

The failure is categorical for the sign, but small in apparent longitude. Near a station the velocity itself is close to zero. The $99.3\%$ figure measures the extent of agreement, whereas the row tests ask whether there is \emph{any} interval of disagreement. The same four-minute window works in every paired row for Mars.

\section{A lower bound for all five planets}\label{five}
We now prove Theorem~\ref{universal}. A useful feature of the proof is that the numbers printed in the station columns never enter it. Only the arguments in the first two columns matter. The conclusion therefore applies to any correction that retains a single answer for both arguments.

\subsection*{The parameters}
Take the observer as origin and the apogee along the positive horizontal axis. Time is measured in radians of mean centre $M$, so that $w=(n+m)/n$ for daily motions $n$ in mean longitude and $m$ in anomaly. We use the fixed-apsides convention throughout this section. Table~\ref{par} gives the inputs from \cite[IX.3, IX--XI]{toomer} and \cite[Table~12.1 and \S12.2]{vb}. In the last two columns the six places after the semicolon are successive sixtieths of a degree. The common scale cancels in $w$.

\begin{table}[ht]
\caption{Parameters for a deferent radius of 60. The Mercury eccentricity specifies the equant distance and the radius of the small circle.}\label{par}
\centering\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Planet & $e$ & $r$ & $n$ & $m$\\
\midrule
Saturn  & $3;25$ & $6;30$ & $0;02,00,33,31,28,51$ & $0;57,07,43,41,43,40$\\
Jupiter & $2;45$ & $11;30$ & $0;04,59,14,26,46,31$ & $0;54,09,02,46,26,00$\\
Mars & $6$ & $39;30$ & $0;31,26,36,53,51,33$ & $0;27,41,40,19,20,58$\\
Venus & $1;15$ & $43;10$ & $0;59,08,17,13,12,31$ & $0;36,59,25,53,11,28$\\
Mercury & $3$ & $22;30$ & $0;59,08,17,13,12,31$ & $3;06,24,06,59,35,50$\\
\bottomrule
\end{tabular}
\end{table}

\subsection*{The ray and the moving circle}
Write $c=\cos M$, $s=\sin M$. Let $Q=(E,0)$ be the equant and $G$ the deferent centre. For the three superior planets and Venus, $E=2e$ and $G=(e,0)$. For Mercury, $E=e$ and $G=(2e+ec,-es)$. Thus Mercury's deferent centre itself moves clockwise on a small circle. Resolve $G-Q$ along $(c,s)$ and $(-s,c)$, calling the components $p,q$. This gives
\[
(p,q)=
\begin{cases}
 (-ec,es) & \text{for the four fixed centres},\\
 (e(c+\cos 2M),-e(s+\sin 2M)) & \text{for Mercury}.
\end{cases}
\]
In both constructions $|G-Q|<60$. The forward intersection with the deferent is
\[
 d=\sqrt{3600-q^2},\quad f=p+d,\quad C=(X,Y)=(E+fc,fs).
\]
Indeed $(f-p)^2+q^2=3600$ and $d>|p|$. With a prime denoting $d/dM$, put
\[
 g=df'=dp'-qq',\qquad (U,T)=dC'=(gc-dfs,gs+dfc).
\]
These equations include the motion of $G$. In particular, replacing $e$ in the fixed-centre formula by Mercury's eccentricity would give the wrong derivative.

\subsection*{How far apart are the stations?}
Set $L=X^2+Y^2$, $K=XT-YU$, $H=XU+YT$, $W=(m+n)d$. Since $R=\sqrt L$, $h=H/(dR)$ and $\ell=K/(dL)$, multiplying \eqref{polar} by $ndR>0$ gives
\begin{equation}\label{scaled}
 A+B\cos a+D\sin a,\qquad
 A=R(nK+r^2W),\quad B=r(nK+WL),\quad D=-rnH .
\end{equation}
The letters $A,B,D$ here are local to this section. Under $M\mapsto -M$, $X$ and $T$ are even, $Y$ and $U$ odd. Hence the reflected expression is $A+B\cos a-D\sin a$. The two terms in \eqref{scaled} involving the anomaly are equivalent to those in Hadravov\'a and Hadrava \cite[p.~534, (24.10)]{hh}, after rescaling and translating their notation.

\begin{proof}[Proof of Theorem~\ref{universal}]
The finite inequalities needed for every pair are
\begin{equation}\label{checks}
 d>0,\qquad L>0,\qquad 0<A<B,\qquad B<6500\,|D|.
\end{equation}
We give the verification below. Put $t=\arctan(|D|/B)$ and $\mu=\arccos(-A\cos t/B)$. After possibly exchanging the arguments, multiplying their expressions by $\cos t$ gives
\[
 B\{\cos(a-t)-\cos\mu\},\qquad B\{\cos(a+t)-\cos\mu\}.
\]
Since $0<t<\pi/2$ and $-\cos t<\cos\mu<\cos t$, one has $t<\mu<\pi-t$. Thus the two first stations are $\mu-t$ and $\mu+t$. Each expression has exactly one zero on $(0,\pi)$, as is also seen by putting $z=\tan(a/2)$ in \eqref{scaled}. The quadratic $(A-B)z^2\pm2Dz+A+B$ has roots of opposite signs. Both expressions start positive and end negative, so their signs differ strictly between the two zeros. On this interval $r\sin a>0$, ensuring that the apparent longitude is defined.

The angular separation is therefore
\begin{equation}\label{width}
 \Delta=2\arctan\frac{|D|}{B}
 =2\arctan\frac{|h|}{R(\ell+w)}
 >2\arctan(1/6500)>\frac{\pi}{10800}.
\end{equation}
For the final inequality, $\arctan(1/6500)$ exceeds its sine $1/\sqrt{6500^2+1}>1/6540$ and $\pi<3.3$. The epicycle radius cancels from the separation, though it affects the location of the interval.

For completeness, the following finite calculation verifies \eqref{checks}. Start with $\cos(\pi/5)=(1+\sqrt5)/4$ and the positive sine obtained by taking a square root. Subtract $\pi/6$ by the angle addition formulas to obtain the step $\pi/30$. Starting from $(1,0)$, apply this rotation successively $29$ times. At each step evaluate the preceding formulas with each of the five lines of Table~\ref{par}. In the Mercury case use
\[
 p'=-e(s+4sc),\qquad q'=-e(c+2(c^2-s^2)).
\]
Use integer endpoints on a grid of mesh $10^{-18}$. Addition and negation are exact. For products take the least and greatest of the four endpoint products, rounding outwards. Enclose a square root by the integer square roots of the nonnegative endpoint numerators multiplied by $10^{18}$, increasing the upper result by one unit. The rates may be multiplied by $60^6$ before evaluation. In all $145$ evaluations the lower endpoints of $d,L,A$ are positive, the upper endpoint of $A$ is below the lower endpoint of $B$, and the upper endpoint of $B$ is below $6500$ times the lower endpoint of either $D$ or $-D$. The Lean proof verifies the enclosure rules, the rotation, the derivative and all these integer comparisons. The same calculation applies at $2\pi-M$ by periodicity.
\end{proof}

\begin{table}[ht]
\caption{First-station separations in arcminutes of anomaly and counts out of 29 pairs per planet. The last three columns count opposite directions at the printed first station $u$, six arcminutes later and throughout the indicated band.}\label{results}
\centering\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Planet & Minimum & At $M$ & Maximum & At $u$ & $u+6'$ & $[u+4',u+8']$\\
\midrule
Saturn  & 1.076 & $6^\circ$ & 13.042 & 28 & 9 & 0\\
Jupiter & 2.149 & $6^\circ$ & 24.699 & 26 & 22 & 19\\
Mars & 17.854 & $6^\circ$ & 244.710 & 29 & 29 & 29\\
Venus & 5.332 & $6^\circ$ & 54.577 & 29 & 27 & 25\\
Mercury & 1.676 & $120^\circ$ & 225.437 & 19 & 19 & 16\\
\midrule
All five & & & & 131 & 106 & 89\\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize]
\definecolor{earlier}{RGB}{160,63,14}
\foreach \v in {6,30,60,90,120,150,174}{
  \draw[black!13] ({(\v-6)/16},0) -- ({(\v-6)/16},7.15);
  \node[below] at ({(\v-6)/16},-.05) {$\v^\circ$};
}
\node at (5.25,-.73) {Mean centre $M$};
\node[anchor=west,font=\small] at (-2.25,7.65) {Signed separation $a_1(M)-a_1(360^\circ-M)$ in arcminutes};

\node[anchor=east] at (-.83,6.5200) {Saturn};
\node[anchor=east,font=\scriptsize] at (-.08,7.0800) {14};
\node[anchor=east,font=\scriptsize] at (-.08,6.0000) {0};
\draw[black!45] (-.05,6.0000)--(10.6,6.0000);\draw[black!18] (-.05,7.0800)--(10.6,7.0800);
\draw[inkblue!55] (0.000,6.00000)--(0.000,6.08298);\fill[inkblue] (0.000,6.08298) circle (1.32pt);
\draw[inkblue!55] (0.375,6.00000)--(0.375,6.16560);\fill[inkblue] (0.375,6.16560) circle (1.32pt);
\draw[inkblue!55] (0.750,6.00000)--(0.750,6.24750);\fill[inkblue] (0.750,6.24750) circle (1.32pt);
\draw[inkblue!55] (1.125,6.00000)--(1.125,6.32829);\fill[inkblue] (1.125,6.32829) circle (1.32pt);
\draw[inkblue!55] (1.500,6.00000)--(1.500,6.40755);\fill[inkblue] (1.500,6.40755) circle (1.32pt);
\draw[inkblue!55] (1.875,6.00000)--(1.875,6.48480);\fill[inkblue] (1.875,6.48480) circle (1.32pt);
\draw[inkblue!55] (2.250,6.00000)--(2.250,6.55951);\fill[inkblue] (2.250,6.55951) circle (1.32pt);
\draw[inkblue!55] (2.625,6.00000)--(2.625,6.63112);\fill[inkblue] (2.625,6.63112) circle (1.32pt);
\draw[inkblue!55] (3.000,6.00000)--(3.000,6.69894);\fill[inkblue] (3.000,6.69894) circle (1.32pt);
\draw[inkblue!55] (3.375,6.00000)--(3.375,6.76227);\fill[inkblue] (3.375,6.76227) circle (1.32pt);
\draw[inkblue!55] (3.750,6.00000)--(3.750,6.82031);\fill[inkblue] (3.750,6.82031) circle (1.32pt);
\draw[inkblue!55] (4.125,6.00000)--(4.125,6.87219);\fill[inkblue] (4.125,6.87219) circle (1.32pt);
\draw[inkblue!55] (4.500,6.00000)--(4.500,6.91700);\fill[inkblue] (4.500,6.91700) circle (1.32pt);
\draw[inkblue!55] (4.875,6.00000)--(4.875,6.95377);\fill[inkblue] (4.875,6.95377) circle (1.32pt);
\draw[inkblue!55] (5.250,6.00000)--(5.250,6.98153);\fill[inkblue] (5.250,6.98153) circle (1.32pt);
\draw[inkblue!55] (5.625,6.00000)--(5.625,6.99929);\fill[inkblue] (5.625,6.99929) circle (1.32pt);
\draw[inkblue!55] (6.000,6.00000)--(6.000,7.00612);\fill[inkblue] (6.000,7.00612) circle (1.32pt);
\draw[inkblue!55] (6.375,6.00000)--(6.375,7.00114);\fill[inkblue] (6.375,7.00114) circle (1.32pt);
\draw[inkblue!55] (6.750,6.00000)--(6.750,6.98363);\fill[inkblue] (6.750,6.98363) circle (1.32pt);
\draw[inkblue!55] (7.125,6.00000)--(7.125,6.95300);\fill[inkblue] (7.125,6.95300) circle (1.32pt);
\draw[inkblue!55] (7.500,6.00000)--(7.500,6.90889);\fill[inkblue] (7.500,6.90889) circle (1.32pt);
\draw[inkblue!55] (7.875,6.00000)--(7.875,6.85122);\fill[inkblue] (7.875,6.85122) circle (1.32pt);
\draw[inkblue!55] (8.250,6.00000)--(8.250,6.78019);\fill[inkblue] (8.250,6.78019) circle (1.32pt);
\draw[inkblue!55] (8.625,6.00000)--(8.625,6.69637);\fill[inkblue] (8.625,6.69637) circle (1.32pt);
\draw[inkblue!55] (9.000,6.00000)--(9.000,6.60067);\fill[inkblue] (9.000,6.60067) circle (1.32pt);
\draw[inkblue!55] (9.375,6.00000)--(9.375,6.49436);\fill[inkblue] (9.375,6.49436) circle (1.32pt);
\draw[inkblue!55] (9.750,6.00000)--(9.750,6.37908);\fill[inkblue] (9.750,6.37908) circle (1.32pt);
\draw[inkblue!55] (10.125,6.00000)--(10.125,6.25677);\fill[inkblue] (10.125,6.25677) circle (1.32pt);
\draw[inkblue!55] (10.500,6.00000)--(10.500,6.12962);\fill[inkblue] (10.500,6.12962) circle (1.32pt);
\node[anchor=east] at (-.83,5.1200) {Jupiter};
\node[anchor=east,font=\scriptsize] at (-.08,5.6800) {26};
\node[anchor=east,font=\scriptsize] at (-.08,4.6000) {0};
\draw[black!45] (-.05,4.6000)--(10.6,4.6000);\draw[black!18] (-.05,5.6800)--(10.6,5.6800);
\draw[inkblue!55] (0.000,4.60000)--(0.000,4.68927);\fill[inkblue] (0.000,4.68927) circle (1.32pt);
\draw[inkblue!55] (0.375,4.60000)--(0.375,4.77804);\fill[inkblue] (0.375,4.77804) circle (1.32pt);
\draw[inkblue!55] (0.750,4.60000)--(0.750,4.86579);\fill[inkblue] (0.750,4.86579) circle (1.32pt);
\draw[inkblue!55] (1.125,4.60000)--(1.125,4.95201);\fill[inkblue] (1.125,4.95201) circle (1.32pt);
\draw[inkblue!55] (1.500,4.60000)--(1.500,5.03614);\fill[inkblue] (1.500,5.03614) circle (1.32pt);
\draw[inkblue!55] (1.875,4.60000)--(1.875,5.11758);\fill[inkblue] (1.875,5.11758) circle (1.32pt);
\draw[inkblue!55] (2.250,4.60000)--(2.250,5.19570);\fill[inkblue] (2.250,5.19570) circle (1.32pt);
\draw[inkblue!55] (2.625,4.60000)--(2.625,5.26983);\fill[inkblue] (2.625,5.26983) circle (1.32pt);
\draw[inkblue!55] (3.000,4.60000)--(3.000,5.33924);\fill[inkblue] (3.000,5.33924) circle (1.32pt);
\draw[inkblue!55] (3.375,4.60000)--(3.375,5.40315);\fill[inkblue] (3.375,5.40315) circle (1.32pt);
\draw[inkblue!55] (3.750,4.60000)--(3.750,5.46076);\fill[inkblue] (3.750,5.46076) circle (1.32pt);
\draw[inkblue!55] (4.125,4.60000)--(4.125,5.51122);\fill[inkblue] (4.125,5.51122) circle (1.32pt);
\draw[inkblue!55] (4.500,4.60000)--(4.500,5.55366);\fill[inkblue] (4.500,5.55366) circle (1.32pt);
\draw[inkblue!55] (4.875,4.60000)--(4.875,5.58719);\fill[inkblue] (4.875,5.58719) circle (1.32pt);
\draw[inkblue!55] (5.250,4.60000)--(5.250,5.61095);\fill[inkblue] (5.250,5.61095) circle (1.32pt);
\draw[inkblue!55] (5.625,4.60000)--(5.625,5.62412);\fill[inkblue] (5.625,5.62412) circle (1.32pt);
\draw[inkblue!55] (6.000,4.60000)--(6.000,5.62595);\fill[inkblue] (6.000,5.62595) circle (1.32pt);
\draw[inkblue!55] (6.375,4.60000)--(6.375,5.61578);\fill[inkblue] (6.375,5.61578) circle (1.32pt);
\draw[inkblue!55] (6.750,4.60000)--(6.750,5.59310);\fill[inkblue] (6.750,5.59310) circle (1.32pt);
\draw[inkblue!55] (7.125,4.60000)--(7.125,5.55757);\fill[inkblue] (7.125,5.55757) circle (1.32pt);
\draw[inkblue!55] (7.500,4.60000)--(7.500,5.50906);\fill[inkblue] (7.500,5.50906) circle (1.32pt);
\draw[inkblue!55] (7.875,4.60000)--(7.875,5.44769);\fill[inkblue] (7.875,5.44769) circle (1.32pt);
\draw[inkblue!55] (8.250,4.60000)--(8.250,5.37385);\fill[inkblue] (8.250,5.37385) circle (1.32pt);
\draw[inkblue!55] (8.625,4.60000)--(8.625,5.28821);\fill[inkblue] (8.625,5.28821) circle (1.32pt);
\draw[inkblue!55] (9.000,4.60000)--(9.000,5.19175);\fill[inkblue] (9.000,5.19175) circle (1.32pt);
\draw[inkblue!55] (9.375,4.60000)--(9.375,5.08572);\fill[inkblue] (9.375,5.08572) circle (1.32pt);
\draw[inkblue!55] (9.750,4.60000)--(9.750,4.97166);\fill[inkblue] (9.750,4.97166) circle (1.32pt);
\draw[inkblue!55] (10.125,4.60000)--(10.125,4.85135);\fill[inkblue] (10.125,4.85135) circle (1.32pt);
\draw[inkblue!55] (10.500,4.60000)--(10.500,4.72676);\fill[inkblue] (10.500,4.72676) circle (1.32pt);
\node[anchor=east] at (-.83,3.7200) {Mars};
\node[anchor=east,font=\scriptsize] at (-.08,4.2800) {250};
\node[anchor=east,font=\scriptsize] at (-.08,3.2000) {0};
\draw[black!45] (-.05,3.2000)--(10.6,3.2000);\draw[black!18] (-.05,4.2800)--(10.6,4.2800);
\draw[inkblue!55] (0.000,3.20000)--(0.000,3.27713);\fill[inkblue] (0.000,3.27713) circle (1.32pt);
\draw[inkblue!55] (0.375,3.20000)--(0.375,3.35415);\fill[inkblue] (0.375,3.35415) circle (1.32pt);
\draw[inkblue!55] (0.750,3.20000)--(0.750,3.43094);\fill[inkblue] (0.750,3.43094) circle (1.32pt);
\draw[inkblue!55] (1.125,3.20000)--(1.125,3.50733);\fill[inkblue] (1.125,3.50733) circle (1.32pt);
\draw[inkblue!55] (1.500,3.20000)--(1.500,3.58314);\fill[inkblue] (1.500,3.58314) circle (1.32pt);
\draw[inkblue!55] (1.875,3.20000)--(1.875,3.65808);\fill[inkblue] (1.875,3.65808) circle (1.32pt);
\draw[inkblue!55] (2.250,3.20000)--(2.250,3.73182);\fill[inkblue] (2.250,3.73182) circle (1.32pt);
\draw[inkblue!55] (2.625,3.20000)--(2.625,3.80393);\fill[inkblue] (2.625,3.80393) circle (1.32pt);
\draw[inkblue!55] (3.000,3.20000)--(3.000,3.87386);\fill[inkblue] (3.000,3.87386) circle (1.32pt);
\draw[inkblue!55] (3.375,3.20000)--(3.375,3.94096);\fill[inkblue] (3.375,3.94096) circle (1.32pt);
\draw[inkblue!55] (3.750,3.20000)--(3.750,4.00446);\fill[inkblue] (3.750,4.00446) circle (1.32pt);
\draw[inkblue!55] (4.125,3.20000)--(4.125,4.06345);\fill[inkblue] (4.125,4.06345) circle (1.32pt);
\draw[inkblue!55] (4.500,3.20000)--(4.500,4.11688);\fill[inkblue] (4.500,4.11688) circle (1.32pt);
\draw[inkblue!55] (4.875,3.20000)--(4.875,4.16362);\fill[inkblue] (4.875,4.16362) circle (1.32pt);
\draw[inkblue!55] (5.250,3.20000)--(5.250,4.20238);\fill[inkblue] (5.250,4.20238) circle (1.32pt);
\draw[inkblue!55] (5.625,3.20000)--(5.625,4.23182);\fill[inkblue] (5.625,4.23182) circle (1.32pt);
\draw[inkblue!55] (6.000,3.20000)--(6.000,4.25054);\fill[inkblue] (6.000,4.25054) circle (1.32pt);
\draw[inkblue!55] (6.375,3.20000)--(6.375,4.25715);\fill[inkblue] (6.375,4.25715) circle (1.32pt);
\draw[inkblue!55] (6.750,3.20000)--(6.750,4.25029);\fill[inkblue] (6.750,4.25029) circle (1.32pt);
\draw[inkblue!55] (7.125,3.20000)--(7.125,4.22877);\fill[inkblue] (7.125,4.22877) circle (1.32pt);
\draw[inkblue!55] (7.500,3.20000)--(7.500,4.19158);\fill[inkblue] (7.500,4.19158) circle (1.32pt);
\draw[inkblue!55] (7.875,3.20000)--(7.875,4.13805);\fill[inkblue] (7.875,4.13805) circle (1.32pt);
\draw[inkblue!55] (8.250,3.20000)--(8.250,4.06789);\fill[inkblue] (8.250,4.06789) circle (1.32pt);
\draw[inkblue!55] (8.625,3.20000)--(8.625,3.98131);\fill[inkblue] (8.625,3.98131) circle (1.32pt);
\draw[inkblue!55] (9.000,3.20000)--(9.000,3.87905);\fill[inkblue] (9.000,3.87905) circle (1.32pt);
\draw[inkblue!55] (9.375,3.20000)--(9.375,3.76248);\fill[inkblue] (9.375,3.76248) circle (1.32pt);
\draw[inkblue!55] (9.750,3.20000)--(9.750,3.63355);\fill[inkblue] (9.750,3.63355) circle (1.32pt);
\draw[inkblue!55] (10.125,3.20000)--(10.125,3.49478);\fill[inkblue] (10.125,3.49478) circle (1.32pt);
\draw[inkblue!55] (10.500,3.20000)--(10.500,3.34915);\fill[inkblue] (10.500,3.34915) circle (1.32pt);
\node[anchor=east] at (-.83,2.3200) {Venus};
\node[anchor=east,font=\scriptsize] at (-.08,2.8800) {56};
\node[anchor=east,font=\scriptsize] at (-.08,1.8000) {0};
\draw[black!45] (-.05,1.8000)--(10.6,1.8000);\draw[black!18] (-.05,2.8800)--(10.6,2.8800);
\draw[inkblue!55] (0.000,1.80000)--(0.000,1.90282);\fill[inkblue] (0.000,1.90282) circle (1.32pt);
\draw[inkblue!55] (0.375,1.80000)--(0.375,2.00474);\fill[inkblue] (0.375,2.00474) circle (1.32pt);
\draw[inkblue!55] (0.750,1.80000)--(0.750,2.10484);\fill[inkblue] (0.750,2.10484) circle (1.32pt);
\draw[inkblue!55] (1.125,1.80000)--(1.125,2.20223);\fill[inkblue] (1.125,2.20223) circle (1.32pt);
\draw[inkblue!55] (1.500,1.80000)--(1.500,2.29600);\fill[inkblue] (1.500,2.29600) circle (1.32pt);
\draw[inkblue!55] (1.875,1.80000)--(1.875,2.38528);\fill[inkblue] (1.875,2.38528) circle (1.32pt);
\draw[inkblue!55] (2.250,1.80000)--(2.250,2.46918);\fill[inkblue] (2.250,2.46918) circle (1.32pt);
\draw[inkblue!55] (2.625,1.80000)--(2.625,2.54684);\fill[inkblue] (2.625,2.54684) circle (1.32pt);
\draw[inkblue!55] (3.000,1.80000)--(3.000,2.61744);\fill[inkblue] (3.000,2.61744) circle (1.32pt);
\draw[inkblue!55] (3.375,1.80000)--(3.375,2.68015);\fill[inkblue] (3.375,2.68015) circle (1.32pt);
\draw[inkblue!55] (3.750,1.80000)--(3.750,2.73423);\fill[inkblue] (3.750,2.73423) circle (1.32pt);
\draw[inkblue!55] (4.125,1.80000)--(4.125,2.77895);\fill[inkblue] (4.125,2.77895) circle (1.32pt);
\draw[inkblue!55] (4.500,1.80000)--(4.500,2.81367);\fill[inkblue] (4.500,2.81367) circle (1.32pt);
\draw[inkblue!55] (4.875,1.80000)--(4.875,2.83782);\fill[inkblue] (4.875,2.83782) circle (1.32pt);
\draw[inkblue!55] (5.250,1.80000)--(5.250,2.85090);\fill[inkblue] (5.250,2.85090) circle (1.32pt);
\draw[inkblue!55] (5.625,1.80000)--(5.625,2.85255);\fill[inkblue] (5.625,2.85255) circle (1.32pt);
\draw[inkblue!55] (6.000,1.80000)--(6.000,2.84250);\fill[inkblue] (6.000,2.84250) circle (1.32pt);
\draw[inkblue!55] (6.375,1.80000)--(6.375,2.82061);\fill[inkblue] (6.375,2.82061) circle (1.32pt);
\draw[inkblue!55] (6.750,1.80000)--(6.750,2.78691);\fill[inkblue] (6.750,2.78691) circle (1.32pt);
\draw[inkblue!55] (7.125,1.80000)--(7.125,2.74156);\fill[inkblue] (7.125,2.74156) circle (1.32pt);
\draw[inkblue!55] (7.500,1.80000)--(7.500,2.68489);\fill[inkblue] (7.500,2.68489) circle (1.32pt);
\draw[inkblue!55] (7.875,1.80000)--(7.875,2.61739);\fill[inkblue] (7.875,2.61739) circle (1.32pt);
\draw[inkblue!55] (8.250,1.80000)--(8.250,2.53975);\fill[inkblue] (8.250,2.53975) circle (1.32pt);
\draw[inkblue!55] (8.625,1.80000)--(8.625,2.45278);\fill[inkblue] (8.625,2.45278) circle (1.32pt);
\draw[inkblue!55] (9.000,1.80000)--(9.000,2.35748);\fill[inkblue] (9.000,2.35748) circle (1.32pt);
\draw[inkblue!55] (9.375,1.80000)--(9.375,2.25499);\fill[inkblue] (9.375,2.25499) circle (1.32pt);
\draw[inkblue!55] (9.750,1.80000)--(9.750,2.14658);\fill[inkblue] (9.750,2.14658) circle (1.32pt);
\draw[inkblue!55] (10.125,1.80000)--(10.125,2.03363);\fill[inkblue] (10.125,2.03363) circle (1.32pt);
\draw[inkblue!55] (10.500,1.80000)--(10.500,1.91759);\fill[inkblue] (10.500,1.91759) circle (1.32pt);
\node[anchor=east] at (-.83,0.9200) {Mercury};
\node[anchor=east,font=\scriptsize] at (-.08,1.4800) {240};
\node[anchor=east,font=\scriptsize] at (-.08,0.4000) {0};
\draw[black!45] (-.05,0.4000)--(10.6,0.4000);\draw[black!18] (-.05,1.4800)--(10.6,1.4800);
\draw[inkblue!55] (0.000,0.40000)--(0.000,0.57576);\fill[inkblue] (0.000,0.57576) circle (1.32pt);
\draw[inkblue!55] (0.375,0.40000)--(0.375,0.74612);\fill[inkblue] (0.375,0.74612) circle (1.32pt);
\draw[inkblue!55] (0.750,0.40000)--(0.750,0.90588);\fill[inkblue] (0.750,0.90588) circle (1.32pt);
\draw[inkblue!55] (1.125,0.40000)--(1.125,1.05015);\fill[inkblue] (1.125,1.05015) circle (1.32pt);
\draw[inkblue!55] (1.500,0.40000)--(1.500,1.17460);\fill[inkblue] (1.500,1.17460) circle (1.32pt);
\draw[inkblue!55] (1.875,0.40000)--(1.875,1.27557);\fill[inkblue] (1.875,1.27557) circle (1.32pt);
\draw[inkblue!55] (2.250,0.40000)--(2.250,1.35025);\fill[inkblue] (2.250,1.35025) circle (1.32pt);
\draw[inkblue!55] (2.625,0.40000)--(2.625,1.39681);\fill[inkblue] (2.625,1.39681) circle (1.32pt);
\draw[inkblue!55] (3.000,0.40000)--(3.000,1.41447);\fill[inkblue] (3.000,1.41447) circle (1.32pt);
\draw[inkblue!55] (3.375,0.40000)--(3.375,1.40351);\fill[inkblue] (3.375,1.40351) circle (1.32pt);
\draw[inkblue!55] (3.750,0.40000)--(3.750,1.36532);\fill[inkblue] (3.750,1.36532) circle (1.32pt);
\draw[inkblue!55] (4.125,0.40000)--(4.125,1.30227);\fill[inkblue] (4.125,1.30227) circle (1.32pt);
\draw[inkblue!55] (4.500,0.40000)--(4.500,1.21762);\fill[inkblue] (4.500,1.21762) circle (1.32pt);
\draw[inkblue!55] (4.875,0.40000)--(4.875,1.11538);\fill[inkblue] (4.875,1.11538) circle (1.32pt);
\draw[inkblue!55] (5.250,0.40000)--(5.250,1.00017);\fill[inkblue] (5.250,1.00017) circle (1.32pt);
\draw[inkblue!55] (5.625,0.40000)--(5.625,0.87697);\fill[inkblue] (5.625,0.87697) circle (1.32pt);
\draw[inkblue!55] (6.000,0.40000)--(6.000,0.75101);\fill[inkblue] (6.000,0.75101) circle (1.32pt);
\draw[inkblue!55] (6.375,0.40000)--(6.375,0.62751);\fill[inkblue] (6.375,0.62751) circle (1.32pt);
\draw[inkblue!55] (6.750,0.40000)--(6.750,0.51149);\fill[inkblue] (6.750,0.51149) circle (1.32pt);
\draw[inkblue!55] (7.125,0.40000)--(7.125,0.40754);\fill[inkblue] (7.125,0.40754) circle (1.32pt);
\draw[earlier!55] (7.500,0.40000)--(7.500,0.31962);\fill[earlier] (7.500,0.31962) circle (1.32pt);
\draw[earlier!55] (7.875,0.40000)--(7.875,0.25085);\fill[earlier] (7.875,0.25085) circle (1.32pt);
\draw[earlier!55] (8.250,0.40000)--(8.250,0.20331);\fill[earlier] (8.250,0.20331) circle (1.32pt);
\draw[earlier!55] (8.625,0.40000)--(8.625,0.17795);\fill[earlier] (8.625,0.17795) circle (1.32pt);
\draw[earlier!55] (9.000,0.40000)--(9.000,0.17454);\fill[earlier] (9.000,0.17454) circle (1.32pt);
\draw[earlier!55] (9.375,0.40000)--(9.375,0.19163);\fill[earlier] (9.375,0.19163) circle (1.32pt);
\draw[earlier!55] (9.750,0.40000)--(9.750,0.22663);\fill[earlier] (9.750,0.22663) circle (1.32pt);
\draw[earlier!55] (10.125,0.40000)--(10.125,0.27601);\fill[earlier] (10.125,0.27601) circle (1.32pt);
\draw[earlier!55] (10.500,0.40000)--(10.500,0.33543);\fill[earlier] (10.500,0.33543) circle (1.32pt);
\end{tikzpicture}
\caption{All 145 comparisons. Each strip has its own vertical scale. Above zero the first station at $M$ occurs at a larger anomaly than its partner. The nine points below zero show the opposite ordering for Mercury. The horizontal positions are the actual grid arguments.}\label{strips}
\end{figure}

\subsection*{What the numerical tests add}
For the first-station columns see the \emph{Almagest} \cite[XII.8, p.~588]{toomer}. The supplement records the transcription. For each entry $u$ the interval calculation evaluates \eqref{scaled} at $u$ for both mean centres. Their product is negative precisely when $u$ lies strictly between the two first stations. This happens in 131 of the 145 pairs, including every pair for Mars and Venus. The 14 exceptions comprise ten pairs for Mercury, three for Jupiter and one for Saturn. In these cases neither configuration is stationary at $u$. Across all 145 pairs, none of the 290 model velocities vanishes exactly at the listed entry. The first three numerical columns of Table~\ref{results} depend only on the model. The last three depend on the entries. The two alternative Jupiter readings in \cite{pal} at $60^\circ$ and $102^\circ$ ($+2'$ and $-1'$) leave all three tests unchanged.

The calculation brackets all 290 roots to $10^{-5}$ arcminute by testing endpoint signs. A separate check uses differences of apparent longitude at an interior point in each pair. Figure~\ref{strips} shows which position turns first.

The narrowest interval explains why no single Mars test should be imposed on all five planets. At Saturn's $6^\circ/354^\circ$ row the two first stations are about $0.736'$ below and $0.340'$ above $112^\circ45'$. Six arcminutes later both are already past. A test $0.7'$ before the entry gives opposite signs. For Mercury the larger first station belongs to $M$ through $120^\circ$ and to $360^\circ-M$ from $126^\circ$ onward. The radial speed changes sign near $120.472^\circ$ \cite[p.~528]{hhgeo}. Consequently a whole-grid statement does not imply a positive lower bound for arbitrary continuous $M$.

\subsection*{Why Mercury misses ten times}
For $M=120^\circ,126^\circ,\ldots,174^\circ$ the listed $u$ precedes both first stations. To separate this effect from the change of order, write the two thresholds as $m_0\pm d_0$ with $d_0>0$. The entry lies between them exactly when $|m_0-u|<d_0$. In these ten rows $m_0-u>d_0$. At $120^\circ$ the two offsets from $u$ are already $+1.414'$ and $+3.090'$, before the order changes. At $162^\circ$ they reach $+42.303'$ and $+80.828'$. Here the table places the midpoint about $61.565'$ too early, more than three times the half-separation. Reversing the order alone cannot account for this displacement.

The four remaining exceptions are Saturn at $174^\circ$ and Jupiter at $6^\circ$, where $u$ follows both stations, and Jupiter at $168^\circ$ and $174^\circ$, where it precedes both. In all fourteen cases Theorem~\ref{universal} still supplies an interval of opposite motion elsewhere.

As a numerical sensitivity check we repeated the calculation first with the $6^\circ$ grid interpreted as true centres, then separately with the apsides advancing by $1^\circ$ per $36525$ days relative to the fixed frame. In the latter test the mean longitude and absolute epicycle rates are retained while the mean centre advances more slowly. The smallest separations were $1.205'$ and $1.075'$ respectively, both for Saturn. These are supplementary computations. The theorem assumes the mean-centre grid and fixed apsides.

\section{Historical scope}

\subsection*{What can a copying error explain?}
At $M=90^\circ$ the moving model places the first station near $164.51^\circ$, while at $270^\circ$ it places it near $160.65^\circ$ (Table~1). Thus at $162^\circ24'$ Mars has yet to reverse in the first configuration and has already reversed in the second. Changing the common first station could switch which answer is wrong. It could never make both right. The effect persists even if the first station is computed exactly at one centre, because its complement belongs to the reflected centre. The same-row subtraction is exact for the concentric construction of XII.1 and only approximate here.

At the two apsides the situation differs. The first station in the printed table exceeds the model value by about $0.68'$ at $0^\circ$ and $5.20'$ at $180^\circ$. The radial velocity vanishes there. Our calculation identifies the discrepancies but cannot determine which steps in the computation or transmission produced them.

\subsection*{The rule and its reception}

The practice of computing one station and recovering the other by subtraction outlasted antiquity. Chab\'as and Goldstein \cite[pp.~118--119]{cg} trace the first-station entries in al-Khw\=arizm\=\i's tables to Ptolemy's \emph{Handy Tables} and describe the first-station columns of the medieval Toledan Tables. This is continuity of a method across centuries. The numerical entries varied, and our tests concern the \emph{Almagest} alone.

Pedersen \cite[pp.~341--343]{ped} explicitly replaces the eccentric construction locally by an osculating Apollonian model. His (11.29) adjusts the angular rates, and (11.33) makes the two station anomalies sum to a full turn. He applies this relation to the station table on p.~351. Neugebauer \cite[pp.~202--205]{neu} reconstructs the interpolation in distance and writes the two branches as $180^\circ\mp\beta$ on p.~205, equation (6). His Mars example on that page pairs $270^\circ$ with $162^\circ18'$. Both authors identify the argument as the mean centre (Pedersen, p.~349, and Neugebauer, p.~204).

Van Brummelen \cite[pp.~316--317]{vb} explicitly explains why Apollonius' theorem does not apply directly to the eccentric model. The distance changes continuously, but Ptolemy holds it fixed locally. MacMinn \cite[pp.~259--260]{mac} differentiates that distance to compute an angular rate. As Appendix~\ref{macapp} shows, the station equation must also include the direct contribution $-rh\sin a$ of radial velocity. MacMinn explicitly excludes Mercury \cite[pp.~257, 261]{mac}. Van Brummelen \cite[pp.~317--321]{vb} compares three computations of the first station. His Mars error plot (p.~324, Fig.~13.4) tests those computations. Table~13.3 prints the $96^\circ$ row twice and omits $90^\circ$, so we use XII.8 directly. MacMinn \cite[pp.~264, 269]{mac} compares arcs and periods for Mars. Agreement in such aggregate quantities cannot establish the sign of the instantaneous velocity at a specified anomaly.

The closest prior result is Hadravov\'a and Hadrava \cite[pp.~533--537]{hh}. Equation (24.10) identifies the sine term that breaks the symmetry. They give the scale of the discrepancy for all five planets and plot Mars and Mercury in Figs.~47--48. Their signed difference $a_1(M)+a_2(M)-360^\circ$ is exactly $a_1(M)-a_1(360^\circ-M)$ by the reflection rule in Section~5. Thus even the quantity whose magnitude we bound has a precedent. Their discussion of neglected radial motion on p.~536 also rules out a priority claim for identifying the cause.

We have found no earlier proof in the works examined of a common strict lower bound of one arcminute at all 145 paired arguments, or of the four-to-eight-arcminute Mars test. The first result concerns the geometry of the argument grid. The second uses the actual entries. Neither requires a claim by Ptolemy that his practical approximation was exact.

\appendix
\section{A correction to MacMinn's distance derivative}\label{macapp}

MacMinn \cite[pp.~258--261]{mac} distinguishes two changes in the motion of the epicycle centre. Its angular speed varies, and its distance from the observer varies. He differentiates the distance in (7) and uses that derivative in (8) to obtain the angular correction. His equations (9)--(10) then locate a station in the local Apollonian model introduced on p.~259. Two separate questions arise. Is the derivative in (7) correct? If corrected, does it give the station of the moving model?

\begin{proposition}\label{derivative}
Write $b$ for MacMinn's deferent radius, $e$ for his eccentricity and $x$ for his mean centrum in radians. For $e^2<b^2$ put
\[
 d=\sqrt{b^2-e^2\sin^2 x},\qquad
 \rho=\sqrt{(d+e\cos x)^2+4e^2\sin^2 x}.
\]
Then MacMinn's equation (5) gives
\begin{equation}\label{corr}
 \rho'=\frac{e\sin x}{\rho}
 \left(2e\cos x-\frac{b^2+e^2\cos(2x)}{d}\right).
\end{equation}
If $B$ denotes the right side of his printed equation (7), then
\[
 \rho'-B=\frac{(e\sin x)^3}{\rho d}.
\]
\end{proposition}
\begin{proof}
Since $d^2-e^2\cos^2 x=b^2-e^2>0$, both $d$ and $d+e\cos x$ are positive, hence so is $\rho$. Write $s=\sin x$ and $c=\cos x$ locally. Differentiating gives $d'=-e^2sc/d$ and
\[
 \rho\rho'=(d+ec)(d'-es)+4e^2sc
 =es\left(2ec-\frac{d^2+e^2c^2}{d}\right).
\]
Now $d^2+e^2c^2=b^2+e^2\cos(2x)$. The printed numerator on p.~260 is $b^2+e^2\cos^2 x$, larger by $e^2s^2$. Subtraction proves the formula.
\end{proof}

The corrected expression also reveals why the difficulty recurs throughout the table. Factoring \eqref{corr} gives
\[
 \rho'=-\frac{e\sin x}{\rho d}(d-e\cos x)^2 .
\]
Since $d>|e\cos x|$, a nonzero eccentricity gives nonzero radial velocity at every mean centre away from the apsides. Thus Proposition~\ref{sym} rules out an exact complementary pair of off-axis stations at \emph{every} such centre.

For Mars at $x=\pi/2$, the derivative is $-6D/R$, whereas (7) gives $-6\cdot3600/(RD)$. These are approximately $-5.882342$ and $-5.941759$ respectively. The discrepancy may be typographical. The printed article does not establish which expression entered the numerical calculations.

At $90^\circ$, correcting the printed formula shifts the first threshold by just $0.008^\circ$. Restoring the radial component of velocity shifts it by a further $1.829^\circ$ (Table~1).

Let $q$ denote MacMinn's signed equation of centre, defined by $q=\arcsin(-2e\sin x/\rho)$ in his (6). In his (8) the product $\sin q\,\rho'$ is unchanged by $x\mapsto 2\pi-x$, since both factors change sign. Thus the angular rate and distance used in (9)--(10) agree at the reflected arguments. The term $-rh\sin a$ in \eqref{polar} changes sign at fixed $a$. No correction confined to the angular rate can supply this missing distinction. MacMinn's iterations (13)--(14) update the configuration between successive stations. His discussion of asymmetry on pp.~267--268 concerns that evolution over time.

\section{Two printed equations for Mercury}\label{mercury}
Hadravov\'a and Hadrava \cite[pp.~536--537]{hh} differentiate the Mercury model and plot its two stations. Two formulas on p.~536 require a distinction between the longitude of the epicycle centre and that of the planet. For this comparison only, adopt their unit deferent and notation. Their $q$ is the ray length $f/60$ above, $e=1/20$, and $r$ is the distance of the centre from the observer. Equations (23.18)--(23.21) in \cite[pp.~528--529]{hhgeo} give the coordinates
\[
 (x,y)=(e+q\cos M,q\sin M),\quad r^2=e^2+q^2+2eq\cos M.
\]
The derivative of the centre longitude $\upsilon$ is therefore
\[
 \upsilon'=\frac{xy'-yx'}{r^2}
 =\frac{q^2+eq\cos M+e q'\sin M}{r^2}.
\]
In (24.18) as printed the middle term in the numerator has a factor $2$. At $M=0$, $q=11/10$, $q'=0$ and the correct value is $22/23$, whereas the printed expression gives $528/529$.

The left side of their (24.19) is precisely the corrected numerator $q(q+e\cos M)+e q'\sin M$. Setting this equal to zero tests whether the \emph{centre} is stationary. It contains neither the epicycle radius nor the anomaly. At $M=0$ it equals $253/200$, yet the planet has a stationary anomaly in $(0,\pi)$. Indeed, in our notation $R=23/20$, $r=3/8$, $\ell=22/23$, $h=0$, and $w>4$. At $a=0$ the determinant is positive, while at $\pi$ it equals $(R-r)(R\ell-rw)<0$. Equation~\eqref{polar} supplies the missing dependence on the epicycle. These checks concern the displayed equations. They do not establish which formulas were used to draw Fig.~48.

\section{Formal verification and reproducibility}

The main declaration is \texttt{Certified.opposite\_motion} in \texttt{Result.lean}. For every element of a five-constructor planet type and every $j$ in \texttt{Fin 29}, it gives endpoints $0<u<v<\pi$ with $v-u>\pi/10800$, vanishing determinant product at the endpoints and strictly negative product throughout. The centres are $\pm(j+1)\pi/30$. The proof uses derivatives of the actual centre coordinates in the determinant. It takes the historical model and parameters as inputs.

\texttt{Intervals.lean} proves the arithmetic enclosures. \texttt{Grid.lean} constructs the coefficients and \texttt{Cases.lean} checks the finite grid by kernel reduction. \texttt{Phase.lean} proves the interval bound. \texttt{Motion.lean} and \texttt{Result.lean} relate the coefficients to the real trajectories. \texttt{Apogee.lean} checks the exact arithmetic of the apogee example in Appendix~\ref{mercury}. The differentiation in that comparison and the continuity argument are given on paper. The original Mars development is summarised in Table~\ref{lean}. The audit for the main development checks 53 theorems and admits only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.
\begin{table}[!htb]
\caption{Selected declarations in \texttt{Stations.lean}.}\label{lean}
\centering\small
\begin{tabular}{@{}ll@{}}
\toprule
Result & Lean declarations in \texttt{Stations}\\
\midrule
Station equation and symmetry & \texttt{polar}, \texttt{obstruction}, \texttt{reflection}\\
Geometry and differentiation & \texttt{ray}, \texttt{center}, \texttt{orbit}, \texttt{velocity}\\
Exact anomaly and width & \texttt{witness}, \texttt{margin}\\
Sign comparison & \texttt{formula}, \texttt{signs}, \texttt{band}\\
Angular derivatives & \texttt{chart}, \texttt{angular}, \texttt{wrong\_direction}, \texttt{mars}\\
Alternative readings & \texttt{alternative\_velocity}, \texttt{alternative}, \texttt{drift}\\
MacMinn's derivative & \texttt{domainM}, \texttt{mac\_deriv}\\
Discrepancy and Mars case & \texttt{mac\_gap}, \texttt{mac\_failure}\\
All nonapsidal centres & \texttt{radial\_nonzero}, \texttt{all\_centres}\\
\bottomrule
\end{tabular}
\end{table}

Work in the directory containing \texttt{Stations.lean}, at the top level of the embedded ZIP or in \texttt{anc/} in the arXiv package. With Lean~4.28.0 run \texttt{lake update}, \texttt{lake exe cache get} and \texttt{bash verify.sh}. Run \texttt{python3 check.py} for Mars and \texttt{python3 paired.py} for the five-planet comparison. The optional \texttt{stress.py} uses \texttt{mpmath}. The textual identifications, numerical extrema, 131-case count, tabular offsets, Mars percentages and sensitivity tests are separate from the Lean bound.

\medskip\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}

\end{document}